\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[paperwidth=7.75in,paperheight=10.25in,margin=0.88in,top=.95in,bottom=.91in,headheight=16pt,headsep=17pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,graphicx,xcolor}
\usepackage[scaled=.92]{helvet}
\usepackage{microtype,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{142F3B}
\definecolor{teal}{HTML}{086B71}
\definecolor{rust}{HTML}{A44024}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Five Planes from One Scale},pdfsubject={Positive overlaps and frame collisions in the Mullet Transform},pdfauthor={Adam Guetz}}
\pdftrailerid{}
\newcommand{\running}{A. Guetz}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\color{teal}\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{teal}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.4ex}{1ex}
\titlespacing*{\subsection}{0pt}{2.1ex}{.7ex}
\setlist{itemsep=2.5pt,topsep=4pt,leftmargin=1.55em}

\renewcommand{\baselinestretch}{1.14}

\newcommand{\lab}[1]{\textcolor{teal}{\sffamily\bfseries #1}}
\newcommand{\lead}[1]{\par\medskip\noindent\lab{#1}\quad}
\newcommand{\parthead}[2]{\clearpage\renewcommand{\running}{#2}\phantomsection\noindent{\color{rust}\sffamily\small\bfseries #1}\par\vspace{1pt}}
\newcommand{\fig}[3]{\par\medskip\noindent\includegraphics[width=\linewidth]{#1.pdf}\par\smallskip\noindent{\small\lab{Figure #2.} #3\par}\smallskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}

\newcommand{\ssec}[1]{Section~\ref{#1}}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\small\bfseries\color{teal}LEARNED RESPONSE LABS\hfill PREPRINT\quad / \quad 21 December 2026}\par
\vspace{15pt}
\noindent{\fontsize{28}{32}\selectfont\sffamily\bfseries\color{ink}Five Planes from One Scale\par}
\smallskip
\noindent{\large\color{ink}Positive overlaps and frame collisions in the Mullet Transform\par}
\medskip\noindent{\large Adam Guetz}\par
\vspace{9pt}\hrule height .5pt\vspace{9pt}
\noindent\lab{Abstract.}
Two neighboring instruments each report eight unlabelled points
on a projective line. Each report gives a triple of marks and a scale.
Keep both triples and just one scale. How many planes could have
produced the surviving data?

\fig{levels}{1}{Reciprocal scales for the same five free marks.
At the dashed level 315 the earlier instrument permits three planes
and the later one two more. The two plots use different windows in
the same plane coordinate $q$. The exact data are on
p.~\pageref{witness}.}

On the strict overlap, general unordered triples or supplied roles
give sharp maxima of three, two and five for an earlier, later or
unassigned scale. With triples identified by start, exceptional
marks double these counts to six, four and ten. If the triples
can also trade places, the maxima are nine, six and fifteen
(pp.~\pageref{exception}--\pageref{exchange}).

With an unknown frame, twelve full trials and one extra
record with both triples and the scale unassigned admit at least
$61\,440$ solutions in one example. There are fifteen planes
on each of $4096$ frame classes.
The extra record lies on a triple intersection of codimension
two in its realizable image. A local argument describes which
candidate frames coincide. In a separate example the equation
graph at fixed targets admits no gradient description under independent
changes of coordinates in pairs, even with the pairing free.
\par\vfill
\noindent{\footnotesize\sffamily\color{teal}Companion to \emph{Thirteen Pairs} and \emph{Eight Pairs}\hfill Proof candidate}

\parthead{I\qquad ONE PLANE}{What is measured}
\section{Two kinds of positivity}\label{setup}

A frame consists of eight vectors $Z_0,\ldots,Z_7$ in a real
five-space with every increasing five-row determinant positive in
one orientation. Denote such a minor by the list of its indices in
brackets. Number cyclically, beginning at the earlier of two given
neighboring instruments. Cyclic shifts preserve positivity.

The input is a three-plane $Y$. Each instrument uses the same
chart, beginning at its own row. At the first one,
\begin{equation}\label{chart}
 \begin{aligned}
    Y&=\langle U_0,V,W\rangle,\qquad U_0=Z_0+qZ_1+hZ_2,\\
    V&=Z_0-kZ_6-rZ_5,\qquad W=Z_0+eZ_6+fZ_7 .
 \end{aligned}
\end{equation}
A \emph{strict} chart has $q,h,k,r,e,f>0$. The overlap requires
this in both charts. Positivity of the frame alone leaves a much
larger real inverse problem \cite{eight}.

\lead{Wall law.}
Take $G_{ijl}=-\det(V,W,Z_i,Z_j,Z_l)$ and put
\[
      M=G_{012},\quad D=G_{013},\quad N=G_{023},\quad C=G_{123}.
\]
The marks are $(-k,e,f)$, and the scale $A$ is given by
\begin{equation}\label{law}
    F=\frac{hN^2}{D(N+qC)},\qquad A=\frac{qF}{(1+q)((1+q)^2+F)}.
\end{equation}
The output before calibration is the unordered set of $0,\infty$
and the two positions
\begin{equation}\label{positions}
     \frac{1+m}{(1-A)m},\qquad
     \frac{(1+m)^2}{(1-A)(1+Am)}
\end{equation}
for each mark $m$, up to a separate projectivity at each start.
The second instrument uses the same rule shifted by one.

General profiles determine their own scales and unordered triples
\cite[Lemma 2]{thirteen}. The test is recalled on
p.~\pageref{calibration}. We erase a scale \emph{after} calibration,
keeping each triple at its start until \ssec{exchange}. Erasing two original positions could remove
a mark and would be a different experiment. We require both
profiles to be regular and uniquely calibrated.

\newpage
\renewcommand{\running}{The inverse counts}
\section{The two results}\label{statements}

\begin{theorem}\label{one}
Fix a strictly positive frame and two neighboring starts. At general
marks the following bounds on distinct planes in the strict overlap
are sharp over the class of frames, on real open sets.
\end{theorem}
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Scale retained&General complex count&Strict maximum\\\midrule
Earlier&12&3\\
Later&8&2\\
One, side forgotten&20&5\\
\bottomrule
\end{tabular}
\end{center}
The complex comparison allows all assignments. For ordered
admissible marks the strict bounds apply without a generality
assumption and are unchanged. The example on p.~\pageref{witness}
realizes all three maxima at one scale. A maximum need not occur
on every frame.

\lead{Repeat with a common unknown frame.}
Use a new plane on each trial. Keep both scales on twelve trials.
A common linear change on frame and planes is invisible, as are
the individual rescalings of rows $3,4,5$. Work modulo these
transformations. A local choice of coordinates on the frame
classes appears on p.~\pageref{frame}.

\begin{theorem}\label{many}
There is a fixed true frame at which the twelve pairs together
with $a$ earlier, $b$ later and $s$ unassigned additional single
scales admit at least
\begin{equation}\label{product}
                           4096\cdot3^a2^b5^s
\end{equation}
distinct solutions for frame and planes on a real open set of input
lists. At least $4096$ different frame classes occur. The extra
trials are independent, with the side forgotten separately when
applicable. All planes belong to both strict charts.
\end{theorem}

The integers $a,b,s$ are arbitrary and finite. We give a local
theorem in any dimension on p.~\pageref{cube}. It explains how
the frames separate, using only variations of true inputs at
the fixed frame. The numerical part checks the hypotheses
at twelve crossings. We do not assert a global upper bound
on the number of frames.

\lead{A different comparison.}
Hold the targets fixed and use the chosen equations as coordinates
on the candidate frames. The last part, p.~\pageref{pivot}, gives the
changes between these coordinates and a test for a potential.

\parthead{II\qquad THE STRICT INTERVAL}{The line of planes}
\section{Fix the marks}\label{strict}

Write the two mark triples as
\[
                 (-k,e,f),\quad(-K,b,c),\qquad K=fc-b .
\]
Here $k,e,f,K,b,c>0$. In this part $b$ denotes a mark. The relation
follows from the neighboring chart, whose last two rows are
\begin{equation}\label{second}
     R-cW=Z_1-ceZ_6-KZ_7,\qquad R=Z_1+bZ_7+cZ_0 .
\end{equation}
Indeed its last row $R$ is the normalized intersection with the
span of $Z_1,Z_7,Z_0$. Subtracting $cW$ gives the row in the span
of $Z_1,Z_6,Z_7$. These intersections are unique on the strict chart
by the consecutive bracket signs of \cite{mullet}.

The five free marks have no other relation. The roles are determined
generically up to exchange of $-k,e$ by the neighboring calculation
\cite[Section 4]{thirteen}. Their signs remove that exchange. At
each order the complex scale degrees are six and four
\cite[Sections 4 and 5]{thirteen}. This gives the comparison in
\ssec{statements}. The two degrees add when the side is forgotten.
The scales are different functions, so equality between them excludes
only finitely many points of a general pencil.

\lead{One real variable.}
All candidate planes have the form
\[
                   Y(r)=\langle V,W,R\rangle
\]
with $V,W$ as in \eqref{chart}. Use the signs
\[
 \begin{aligned}
    p_{ij}&=\det(V,W,R,Z_i,Z_j),\\
    X&=p_{02},\quad J=-p_{01},\quad P=-p_{12},
    \quad U=p_{13},\quad S=-p_{23}.
 \end{aligned}
\]
Then $J=be[01567]r>0$, so these rows are independent. Solving
the relations on $012$ and $123$ gives the coordinates
\begin{equation}\label{fractions}
             q=X/P,\qquad h=J/P,\qquad Q=U/S,\qquad H=P/S .
\end{equation}
Capitals $Q,H$ refer to the later chart. The same bracket $P$ is
the first denominator and the second height numerator.

\newpage
\renewcommand{\running}{Signs and end points}
\section{Four inequalities}\label{interval}

Set $B=be-kK$. For $j=2,3$ use
\[
 \begin{aligned}
 a_j&=[01j67],\quad u_j=[01j56],\quad v_j=[01j57],\\
 w_j&=[1j567],\quad z_j=[0j567],\quad
 t_j=ce\,u_j+K v_j+be\,w_j.
 \end{aligned}
\]
Expanding the determinants gives
\begin{equation}\label{linear}
 P=t_2r-Ba_2,\qquad U=Ba_3-t_3r,\qquad X=M-be\,z_2 r .
\end{equation}
For $I=012,013,023$ we have
\begin{equation}\label{minor}
            G_I=kf[I67]+r(e[I56]+f[I57]).
\end{equation}
For $I=123$ add
$(k+e)[01236]+f[01237]+r[01235]$
to the right hand side of \eqref{minor}. In particular $M,D,N,C$
are positive for $r>0$. The useful identity is
\begin{equation}\label{identity}
                           PN+XC=MS.
\end{equation}
To see this, the coefficient of $R$ in $U_0$ is $M/P$ by taking
brackets with $Z_1,Z_2$. Take brackets instead with $Z_2,Z_3$ to
obtain $N+qC=MS/P$.

\begin{lemma}\label{domain}
The two strict charts on the pencil require exactly
\[
                   r>0,\qquad P>0,\qquad X>0,\qquad U>0 .
\]
On a nonempty interval $q$ decreases strictly from infinity, giving
a coordinate without multiplicity.
\end{lemma}
\begin{proof}
Since $J>0$, positivity of $h$ forces $P>0$ and then $H>0$
forces $S>0$. Conversely \eqref{identity} gives $S>0$ under
the four tests. The rows in $012$ and $123$ complete the two
bases by $M>0$ and its shifted version. The remaining signs are
exactly \eqref{fractions} and \eqref{second}.

Now $U>0$ implies $B>0$. The nonempty interval begins at
$r_0=Ba_2/t_2>0$, where $X>0$ since $X(0)>0$ and $X$ is affine.
The ratio $X/P$ decreases strictly. Its values distinguish planes
since the earlier basis recovers $r$.
\end{proof}

\newpage
\renewcommand{\running}{The later scale}
\section{The later scale has at most two solutions}\label{later}
The later coordinates run along a straight line segment. The
slope of that line will control the shape of the graph.

Put
\[
           L_j=(k+e)u_j+f(k w_j+v_j)-B z_j,\qquad j=2,3 .
\]
Two identities give the signs needed below,
\begin{equation}\label{line}
  P'X-X'P=be\,a_2 L_2,\qquad L_2 U+L_3 P=B[01567]S .
\end{equation}
Here a prime is differentiation in $r$. The first identity follows
from \eqref{linear} and \eqref{minor}. For the second use the later
basis in \eqref{second} with $Z_1+QZ_2+HZ_3$. We have
$p_{50}=k p_{56}$ since $V\in Y$. Expanding this equality in
the later basis gives
\[
                     L_2 Q+L_3 H=B[01567].
\]

By Lemma~\ref{domain} the first identity of \eqref{line} gives
$L_2>0$. Also $L_3/z_3>L_2/z_2$. Indeed each of
$u_j/z_j,v_j/z_j,w_j/z_j$ increases strictly. In each comparison
quotient out the common indices $056,057,567$, respectively.
Write $[ab]'$ for the increasing minor with these indices and
$a<b$ inserted. The first two comparisons use
$[1j]'/[jv]'$ with $v=7,6$. The third uses $[1j]'/[0j]'$.
The numerators of the differences are $[1v]'[23]'$ in the first
two cases and $[01]'[23]'$ in the third by the two-row
Pl\"ucker identity. Hence $L_3>0$.

Thus $H=h_*(Q_*-Q)$ with $h_*,Q_*>0$. The ratio $P/S$
increases strictly by $S(r_0)=X(r_0)C(r_0)/M(r_0)>0$.
The later scale $A_1$ has fixed positive bracket factors, so
for some $\alpha,\beta>0$,
\begin{equation}\label{convex}
 \frac1{A_1}=1+\frac1Q+
               \alpha\frac{(1+Q)^3(1+\beta Q)}{Q(Q_*-Q)} .
\end{equation}
This is strictly convex for $0<Q<Q_*$. Expand $1/(Q_*-Q)$
as a geometric series. The resulting powers $-1,0,1,2,\dots$
have nonnegative coefficients. Each level has at most two
solutions, even if the strict interval cuts this segment short.

\parthead{III\qquad THE EARLIER SCALE}{Ordering the factors}
\section{Where the linear factors lie}\label{factors}

Divide each of $J,M,D,N,C,S$ by $P$. The quotients are
positive multiples of the following monic factors, in order,
\[
              q+y,\quad q+m,\quad q+d,\quad q+n,\quad q+g,\quad q+t .
\]
Indeed $X,P$ form a basis of the affine functions of $r$.
For any one of the six forms $E$ the slope in $q$ of $E/P$
is $E(r_0)/X(r_0)>0$. All six factors are positive on the interval.

\begin{lemma}\label{order}
The shifts satisfy
\[
     y>m>d>n>g,\qquad m>0,\qquad
     \operatorname{sgn}(t-n)=\operatorname{sgn}(n).
\]
\end{lemma}
\begin{proof}
The shift for $E=E_0+r E_1$ is
\[
               \frac{X(0)E_1-X'E_0}{P'E_0-P(0)E_1}.
\]
By \eqref{line} it increases strictly with $E_1/E_0$ for the
first five forms, allowing $+\infty$ for $J$. The shift of $M$
is positive by $M(0)=X(0)>0$ and $M'>X'$.

Along $012,013,023,123$, both $[I56]/[I67]$ and $[I57]/[I67]$
decrease strictly. Contract the two unchanged indices of $I$
and the common 6 or 7. With the notation of \ssec{later} this
compares $[i5]'/[iv]'$ for $v=7,6$. When $i<j$, the numerator of
the old ratio minus the new one is $[ij]'[5v]'>0$.
The relative slopes in \eqref{minor} decrease accordingly.
For the extra summand of $C$ the relative slope is less than
\[
  \frac{[01235]}{k[01236]}<
  \frac{[02357]}{k[02367]}<
  \frac{e[02356]+f[02357]}{kf[02367]} .
\]
The middle comparison contracts $023$ and uses $1<5<6<7$.
The extra term therefore preserves the strict order of relative slopes.

Divide \eqref{identity} by $P^2$. At $q=-n$ the two sides are
positive constants times $n(n-g)$ and $(m-n)(t-n)$, respectively.
This polynomial identity gives the sign assertion.
\end{proof}

\newpage
\renewcommand{\running}{Counting sign changes}
\section{A variation bound for seven poles}\label{variation}

By \eqref{identity}, $N+qC=MS/P$. Substituting into
\eqref{law}, the earlier scale satisfies
\begin{align*}
 \frac1{A_0}
   &=1+\frac1q+\frac{(1+q)^3}{q}
             \frac{(D/P)(M/P)(S/P)}{(J/P)(N/P)^2}\\
   &=1+\frac1q+\frac{c_*}{q}
             \frac{(1+q)^3(q+d)(q+m)(q+t)}{(q+y)(q+n)^2}
\end{align*}
for some $c_*>0$. For a target $a\in(0,1)$ put $L=a/(1-a)$.
We need $q>L$. The level equation is
\begin{equation}\label{level}
       \mathcal R(q)=\frac{(q+1)^3(q+d)(q+m)(q+t)}
                  {(q-L)(q+y)(q+n)^2}=\frac1{L c_*}.
\end{equation}

\begin{lemma}\label{variationlemma}
For a nonzero function $\psi(q)=\sum_i c_i/(q-p_i)$ with real
poles, read the coefficients from the rightmost pole to the
leftmost, combining ties. If their running sums have $j\le2$
changes of sign after zeros are omitted, $\psi$ has at most $j$
distinct zeros to the right of all the poles.
\end{lemma}
\begin{proof}
Let $C(s)=\sum_{p_i\ge s}c_i$. Then
\[
           \psi(q)=\int_{-\infty}^{\max p_i}
                            \frac{C(s)}{(q-s)^2}\,ds .
\]
Suppose $j+1$ distinct zeros $q_i$ exist. A nontrivial linear
combination of the $j+1$ kernels $(q_i-s)^{-2}$ has at most
$j$ zeros counted with multiplicity. Divide by the first kernel
and differentiate. The remaining derivatives are nonzero constant
multiples of $(q_1-s)/(q_i-s)^3$. When there are two, their ratio has
nonvanishing derivative. Rolle's theorem gives the assertion,
including linear independence.

Choose a nontrivial combination vanishing at the $j$ sign changes
of $C$, anywhere in a separating zero interval if needed. Its
zeros are simple and it can be signed to agree with $C$. Its integral
against $C$ is strictly positive, contradicting $\psi(q_i)=0$.
\end{proof}

\newpage
\renewcommand{\running}{The earlier upper bound}
\section{Why three is the limit}\label{three}

The logarithmic derivative of \eqref{level} on the left has the
following poles and coefficients before sorting,
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Pole&$L$&$-n$&$-d$&$-m$&$-t$&$-y$&$-1$\\\midrule
Weight&$-1$&$-2$&$1$&$1$&$1$&$-1$&$3$\\
\bottomrule
\end{tabular}
\end{center}
All admissible $q$ lie strictly to their right. The total is two.
Combining ties deletes intermediate running sums, so we may
use any ordering consistent with Lemma~\ref{order}.

\lead{Case $n\ge0$.}
Begin at $L$. All three unit gains occur after the loss of two
at $-n$. The loss at $-y$ follows the gains at $-d,-m$. Before
the gain of three at $-1$ no sum can be positive. After it the loss
of two can at worst take the sum to zero, and by the time both
losses have been included there are at least two unit gains.
There is at most one change of sign.

\lead{Case $n<0$.}
Set aside $-1$. The order of the remaining events is
\[
                      -t>-n>-d>-m>-y
\]
with $L>0$ inserted before $-m$. The sum can start positive
if $-t$ is first. Starting at $-n$ it is nonpositive. Even if $L$
is still to come, the gain at $-d$ can only bring the sum to zero.
Restore the gain of three at $-1$, after $L,-t,-n$. All sums
from that insertion onwards are positive. There are at most
two changes of sign.

\fig{turn}{2}{The actual pole order at $a=1/315$ in
\ssec{witness}. Omitting the zero sums leaves two changes of sign.}

Lemma~\ref{variationlemma} bounds the number of stationary
points of $\mathcal R$ by one or two, respectively. Rolle's theorem
bounds the level count by two or three. In particular three
earlier planes require $n<0$.

\parthead{IV\qquad SHARPNESS}{The five planes}
\section{One reading attains all three bounds}\label{witness}

Use the moment rows $Z_i=(1,x_i,x_i^2,x_i^3,x_i^4)$ with
\begin{equation}\label{sites}
           (x_0,\dots,x_7)=(0,4,13,44,46,47,75,108).
\end{equation}
Take the triples
\begin{equation}\label{triple}
  \left(-\frac7{100},6,\frac1{100}\right),\qquad
  \left(-\frac1{20},\frac7{2500},\frac{132}{25}\right).
\end{equation}
Only one forward assignment respects the signs and relation.
For example the second negative mark is the difference
$7/2500-(1/100)(132/25)=-1/20$.

All points in the following horizontal range of $q$ lie inside
the strict interval. The table uses floors of reciprocal scales,
so its entries can be checked entirely by integer arithmetic.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$q$&$27/250$&$11/100$&$3/20$&$39/100$&$4/5$\\\midrule
$\lfloor1/A_0\rfloor$&304&308&326&290&329\\
$\lfloor1/A_1\rfloor$&497&297&211&812&1867\\
\bottomrule
\end{tabular}
\end{center}

Read across each row and count crossings of 315. There are
three in the first and two in the second. The upper bounds show
that every crossing is accounted for. The approximate $q$ values
in Figure 1 are
\[
 \begin{aligned}
     A_0=1/315&\qquad 0.11492,\quad 0.20035,\quad 0.70276,\\
     A_1=1/315&\qquad 0.10966,\quad 0.19396.
 \end{aligned}
\]
The equations in $r$, cleared of content and common factors,
have degrees six and four. Their reductions modulo 1019 and 1069
respectively retain their degrees and are irreducible. Thus they
are separable and coprime over the rationals. The five solutions
are simple and distinct. The bracket and calibration checks on
the next page establish regularity on all five planes.

\lead{The role of $Z_4$.}
Replacing 46 by 45 leaves the first row unchanged. Only the later
scale in this experiment uses $Z_4$. Its new row is
$915,549,404,1571,3615$, giving two crossings of 500.

\newpage
\renewcommand{\running}{Checking actual wall readings}
\section{Checking both walls on every sheet}\label{calibration}

In reciprocal coordinates the two positions for a mark are
\[
                  x=\frac{(1-A)m}{1+m},\qquad
                  y=(x-1)(x-1+A).
\]
With the point labels suppressed, try the $8\cdot7$ choices
of ordered endpoints and $6!/3!$ ways to direct and match
the other six points, a total of $6720$ assignments.

Put the proposed endpoints at zero and infinity. Interpolate
the three proposed pairs by
$y=\alpha x^2+\beta x+\gamma$. The remaining common
dilation by $\lambda$ would require
\[
             \alpha=\lambda,\quad \beta=A-2,\quad
             \gamma=(1-A)/\lambda .
\]
Hence $\alpha\gamma+\beta+1=0$ is necessary. The native
assignment satisfies the full equation by construction.

\lead{Finite test.}
At each root below, all wall positions within each profile are
distinct. Only the native assignment passes the necessary test
at either start, including the side whose scale is about to be erased.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Site $x_4$&Target&Prime&$r$&Irreducible mod\\\midrule
46 or 45&$A_0=1/315$&1000037&233275&1019\\
46&$A_1=1/315$&1000003&993490&1069\\
45&$A_1=1/500$&1000003&924008&1009\\
\bottomrule
\end{tabular}
\end{center}
Any false assignment valid at any characteristic-zero root
would satisfy the cleared necessary identity modulo the entire
irreducible equation. Its leading coefficient and the coefficient
denominators are units at the test prime. The identity would
hold at the indicated root, a contradiction. The same calculation
checks the chart factors and all required denominators. Thus one
test root per equation handles all its conjugates.

Strict signs, unique calibration and simple solutions persist
on perturbing marks, target and frame. Since the retained scale
varies simply with the pencil parameter on each branch, this
gives open sets of actual inputs. Theorem~\ref{one} follows from
the counts above and the two upper bounds.\hfill$\square$

\parthead{V\qquad A COMMON FRAME}{Reading a crossing}
\section{Several answers on one frame}\label{frame}

Keep rows $6,7,0,1,2$ fixed as a basis, and normalize the first
entries of rows $3,4,5$ to 1. The remaining twelve entries in
these three rows are independent coordinates near \eqref{sites}.
They describe the observable frame class for adjacent starts
\cite{thirteen}. Let $x$ be their displacements in row order.
Different $x$ give different classes. All increasing minors remain
positive for small changes.

Take twelve independent planes and retain both scales on each.
With marks fixed in trial $i$, the plane has a private parameter
$T_i=-r_i$ and the two scales are a function $g_i(x,T_i)$.
The first step in constructing ambiguity is to find two different
values of $T_i$ that give the same two scales at $x=0$.

\fig{trace}{3}{A crossing for the first trial of
\ssec{trials}. The labels along the curve give $q$. At the crossing
two different planes have the same two mark triples and both
scales in common. Coordinates are rounded reciprocal scales.}

Suppose each of the twelve trials admits such a crossing. That
gives $2^{12}$ lists of planes, all on \emph{one} frame. To turn
them into different frames, we will move one parameter in
each trial at the true frame. The next argument describes exactly
which lists still share a frame near the crossing experiment.

\newpage
\renewcommand{\running}{Local coordinates}
\section{The cube of frame solutions}\label{cube}

The argument works with any number $d$ of frame coordinates
and $d$ trials. Assume $g_i$ is real analytic near two distinct
parameter values $T_i^0,T_i^1$ and
\begin{equation}\label{cross}
 \begin{aligned}
    g_i(0,T_i^0)&=g_i(0,T_i^1),\qquad v_i^a=\partial_Tg_i(0,T_i^a),\\
    \det(v_i^0,v_i^1)&\ne0 .
 \end{aligned}
\end{equation}
For $a=0,1$ let the normal row on frame displacements be
\begin{equation}\label{normal}
             N_i^a(\xi)=\det(v_i^a,\partial_x g_i(0,T_i^a)\,\xi).
\end{equation}

\begin{theorem}\label{faces}
Suppose every matrix with rows $N_i^{\sigma_i}$ is invertible,
one choice per trial. Vary the true targets as
$g_i(0,T_i^0+u_i)$. Each vertex $\sigma$ of the binary cube
has a local solution with frame $x_\sigma(u)$.
Among these solutions, the words giving any one frame form
a face of the cube. Every face can occur as such a class.
At the origin the condition $x_\tau=x_\sigma$ has codimension
the number of positions where $\sigma$ and $\tau$ differ.
\end{theorem}

\lead{Eliminate the private parameters.}
For choice $a$ solve for $T$ near $T_i^a$ by matching the
projections of the prediction and target onto $v_i^a$.
The derivative is nonzero. Take the determinant of $v_i^a$
with the remaining prediction minus target. This gives one
equation $H_i^a(x,u_i)=0$, equivalent locally to a solution
with that label. The eliminated derivative drops out at the
origin, giving
\begin{equation}\label{H}
           dH_i^a=N_i^a\,dx-\det(v_i^a,v_i^0)\,du_i .
\end{equation}
Apply the implicit function theorem to the equations chosen
by $\sigma$. Shrink to one common neighborhood for all choices.
Keep the two parameter intervals in each trial disjoint.
The all-zero word gives the true frame $x_0(u)=0$.

\newpage
\renewcommand{\running}{Which frames coincide}
\subsection{The unchosen equations}\label{residual}

At a chosen vertex $\sigma$ form the residuals of all the
unchosen equations,
\[
                 R_i^\sigma(u)=H_i^{1-\sigma_i}(x_\sigma(u),u_i).
\]
These are coordinates on the \emph{true} $u$-space. Indeed a
tangent vector in the kernel of their derivative satisfies both
linearized equations in \eqref{H} for every $i$. The zero labels
give $dx=0$ by invertibility of the matrix with
rows $N_i^0$. The one labels then give $du=0$ by transversality.

We now have the exact equivalence
\begin{equation}\label{equivalence}
      x_\tau=x_\sigma\quad\Longleftrightarrow\quad
      R_i^\sigma=0\text{ whenever }\tau_i\ne\sigma_i .
\end{equation}
These are the missing equations at the proposed frame, and the
local solution for each word is unique. The words giving this
frame are obtained by independently flipping any of the zero
residuals. Every face through $\sigma$ is realized by setting
exactly those coordinates to zero.

\fig{faces}{4}{For three trials, the vertices giving the frame
of the lower left front vertex are shown in teal. Each zero of
an unchosen equation makes one more binary choice possible.}

Thus the codimension of the equality is the Hamming distance.
The derivative of $x_\tau-x_\sigma$ has that same rank.
In the $\tau$ equations the residuals at $x_\sigma$ are zero
in the common positions and the corresponding $R_i^\sigma$
in the rest. Differentiating gives, up to sign, the invertible
$\tau$ matrix times the derivative of the frame difference.
This proves Theorem~\ref{faces}.\hfill$\square$

\lead{Separating all the solutions.}
There are only finitely many pairwise collision loci. Off their
union all $2^d$ frames are different. This uses only actual input
changes at the fixed true frame.

\parthead{VI\qquad ONE FRAME FOR ALL COUNTS}{The twelve trials}
\section{A reproducible crossing experiment}\label{trials}

Use the true frame \eqref{sites}. In each trial specify $k,e,f,b,c$
in the conventions of \ssec{strict}. The five columns after $i$
are these numbers multiplied by $10^3,10,10^3,10^5,10^2$,
respectively. The last two entries, divided by $10^8$ and negated,
are starting guesses for $T_i^0,T_i^1$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$i$&$10^3k$&$10e$&$10^3f$&$10^5b$&$10^2c$&Seed 0&Seed 1\\\midrule
1&56&73&7&312&582&06254226&01419125\\
2&80&59&13&245&576&03224081&00699085\\
3&73&57&10&211&683&02240140&00630689\\
4&61&60&8&342&392&10065923&02497758\\
5&90&43&11&261&492&03722020&01060695\\
6&79&66&11&263&658&03640332&00570206\\
7&59&73&11&268&623&04302642&01089290\\
8&85&52&13&319&668&03623446&00545316\\
9&67&74&7&340&533&07024420&02292937\\
10&52&66&7&344&504&07862135&02236651\\
11&67&73&7&327&596&05926073&01915012\\
12&77&74&11&320&526&06733715&00956605\\
\bottomrule
\end{tabular}
\end{center}

For instance the first row gives the data in Figure 3. The
guesses are $-0.06254226$ and $-0.01419125$.
The shared target is defined by the nearby exact crossing in
\eqref{cross}. The two rounded guesses need not give identical
readings.

\lead{Functions and derivatives.}
The twelve $g_i$ use \eqref{law} at both starts. At the later
one, replacing $R-cW,R$ by $W,R$ in the bracket factors
leaves the ratios unchanged. The scale derivatives use the
quotient rule. All determinants in these formulas are affine
separately in $T$ and in each single frame coordinate. Evaluate
at $T=0,1$ to get the affine coefficients. Adding one in just
one frame coordinate and subtracting gives their exact first
derivative at the frame. This supplies all the entries in \eqref{normal}.

\newpage
\renewcommand{\running}{Verifying the crossings}
\section{The finite verification}\label{checks}

The supplement uses rational arithmetic and Arb ball operations
with 960-bit working precision. It checks all $56$ increasing frame
minors and reads the inputs on p.~\pageref{trials}.

\lead{One crossing at each trial.}
Suppress $i$ and write $G(t_0,t_1)=g(0,t_0)-g(0,t_1)$.
Take seven Newton steps to get a center $w$. Enclose the derivative
on the closed square of radius $\eta=2^{-360}$ about $w$ by
a matrix $\mathbf J$. Take a point matrix $B$ from an approximate
inverse at $w$. The following tests are entrywise,
\[
      |BG(w)|<\eta/4,\qquad |I-B\mathbf J|<1/8,\qquad
      0\notin\det\mathbf J,\qquad \det B\ne0 .
\]
The map $t\mapsto t-BG(t)$ takes the square into its interior
and has Lipschitz constant below $1/4$ in the sup norm.
There is a unique zero inside, and \eqref{cross} holds there.
The two parameter intervals are disjoint and negative.

\lead{Actual profiles.}
On both intervals and in both charts the tests give positive
first two coordinates, $F>0$ and $0<A<1$. The other signs
follow from the marks and $T<0$. The positive role assignment
is unique by direct enumeration using the mark relation.
For each of the 24 shared profiles use the enclosure at the
first parameter. All pairwise position brackets exclude zero.
Of the $6720$ interpolations only the native one can pass the
necessary test on p.~\pageref{calibration}. That one works by
construction. The second parameter has exactly the same
scales at the crossing.

\lead{All choices together.}
Enclose both normal rows in each trial and take the determinants
of all $4096$ choices in trial order. Every enclosure excludes
zero. Using $T$ as parameter, the counts are
\begin{center}
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Negative&2068&Positive&2028\\\bottomrule
\end{tabular}
\end{center}
This verifies the hypotheses of Theorem~\ref{faces}. These
signs depend on the indicated coordinate conventions.

\newpage
\renewcommand{\running}{A shared example}
\section{Simultaneous strict alternatives}\label{finish}
Take $u$ outside the collision loci of Theorem~\ref{faces}, as
close to zero as desired. The $4096$ different frames all lie
as close as desired to \eqref{sites}. The paired solutions are
regular by the private eliminations and the invertible normal
matrices. Distinctness, positivity and calibration therefore
persist when the true marks are also varied. These marks and
the private parameters give local coordinates on the true planes.

At this same frame the reading in \ssec{witness} has three earlier
and two later simple strict lifts, all disjoint. By the implicit
function theorem, all five persist on a common product
neighborhood of the frame and this new reading. Choose the
$4096$ frames inside that frame neighborhood. For each extra
trial, choose new true inputs independently near the example.
Each frame admits every corresponding lift. This gives
\eqref{product} and proves Theorem~\ref{many}.\hfill$\square$

\lead{Splitting the thirteenth pair.}
Take thirteen scales on each side. At each fixed true frame, thirteen
generic full pairs on thirteen planes recover the frame class and
the planes by \cite{thirteen}. With twelve pairs and one single
scale from each of two new planes, there can still be at least
\[
                           4096\cdot3\cdot2=24\,576
\]
solutions even in the strict overlap. With fewer pairs one may
discard paired inputs from this construction. Thus thirteen is still
the least number of full pairs that guarantees frame recovery
for generic inputs at every fixed true frame. This is an
existence result for exact readings, with no estimate of resistance
to noise or of the size of the neighborhoods.

\lead{What the number counts.}
The factor $4096$ counts different frame classes. The multipliers
three, two and five count different strict planes \emph{on each}
of those classes. They can all occur at once because one frame
supports both the twelve crossings and the single scale example.
Positivity is needed in both parts.

For comparison, without requiring the planes to belong to both
strict charts, the example in \cite{eight} gives the larger lower
bound $4096\cdot12\cdot8=393\,216$. There the retained single
scales can be negative, which excludes strict overlap immediately
by \eqref{law}.

The frame count comes from the twelve pairs. When there are
thirteen pairs the general frame ambiguity is gone, but an
additional plane recorded with only one scale can still be
ambiguous even with that frame supplied.
\parthead{VII\qquad CHANGING COORDINATES}{At fixed readings}
\section{Changing the chosen equations}\label{pivot}
Hold the target readings at their crossings. Now vary the
\emph{candidate frame} $z$ in the twelve coordinates of
\ssec{frame}. This is a different comparison from varying $u$ in
Theorem~\ref{faces}. Use the functions constructed in
\ssec{cube} and write
\[
      h_i(z)=H_i^0(z,0),\qquad k_i(z)=H_i^1(z,0),\qquad
      \mathcal L=\{(h(z),k(z))\}.
\]
The functions vanish at the base frame and their differentials
are the normal rows \eqref{normal}. Another regular defining
function of the same hypersurface gives a nonzero multiple
of its differential there.

Select one equation in each trial as a coordinate. Call the other
one the response. The normal determinants make all $4096$
such projections of $\mathcal L$ local coordinate systems. If
$A$ is the matrix of selected rows and $B$ the remaining rows
in trial order, then the response derivative is $M=BA^{-1}$.

\lead{An exchange.}
Begin with all the $h$ selected. Replace those in $S$ by their
corresponding $k$. Then
\[
          \det M_{SS}=\frac{\det A_{\mathrm{new}}}{\det A},
\]
since $A_{\mathrm{new}}A^{-1}$ is the identity with rows $S$
replaced by the corresponding rows of $M$. Every principal
minor is nonzero. Order $S$ first. The change of derivative is
\begin{equation}\label{pivotformula}
 \begin{pmatrix}P&Q\\R&D\end{pmatrix}
 \longmapsto
 \begin{pmatrix}P^{-1}&-P^{-1}Q\\RP^{-1}&D-RP^{-1}Q\end{pmatrix}.
\end{equation}
This follows by solving for $dh_S$ and substituting in the other
rows. It is the principal pivot transform on $S$.

The calculation works from any vertex. Before differentiation
each change uses the same graph with a new projection. Thus
exchanges are involutions, different exchanges commute with
the labels carried along, and returning to the initial choice
gives the identity germ.

\newpage
\renewcommand{\running}{The test for a potential}
\section{Could the comparison be a gradient?}\label{gradient}

\begin{theorem}\label{pairs}
At the experiment of \ssec{trials}, group the 24 scalar
equations into any twelve pairs. Even after an independent
local $C^1$ diffeomorphism in each pair, the graph $\mathcal L$
cannot have the form $(x,\nabla V(x))$ with one coordinate
and one response taken from each transformed pair.
\end{theorem}

Write the proposed pairs as $(a_i,b_i)$, and their transforms as
$(x_i,y_i)$. If $x$ gives coordinates and $y$ is a gradient,
symmetry of its derivative requires
\begin{equation}\label{area}
     0=\sum_i dx_i\wedge dy_i=\sum_i w_i\, da_i\wedge db_i
                         \qquad\text{on }T_0\mathcal L ,
\end{equation}
where $w_i$ are the nonzero Jacobian determinants of the local
changes. This test is unchanged by reparametrizing the frame.
In fact we will exclude every nontrivial linear relation on the
right.

Orient the pairs so that all the $a_i$ together give coordinates.
The next page shows this is always possible. Write $db=C\,da$.
Then \eqref{area} gives $w_i C_{ij}=w_j C_{ji}$ for $i\ne j$.
When every entry is nonzero, a zero weight forces all weights
to vanish. Any nontrivial relation would therefore require
\begin{equation}\label{triangle}
                         C_{12} C_{23} C_{31}= C_{13} C_{32} C_{21}.
\end{equation}
Each product uses the same three rows and columns once, so
nonzero row and column scalings cannot remedy a failure.

\lead{The original pairing.}
With all $h$ selected, the two products lie in $(-1446,-1445)$
and $(2714,2715)$ respectively. All $220$ triples of trial
indices have unequal products. Fifty give opposite signs.
Already the first three trials exclude a potential in the
original pairing.

\lead{Scope.}
The test concerns this graph of residuals. It places no
restriction on introducing auxiliary variables or using a
potential on a different space.

\newpage
\renewcommand{\running}{Testing every pairing}
\subsection{All pairings from the same matrices}\label{matching}

Superpose the original perfect matching and any proposed one.
Each connected component is an even alternating cycle, including
a doubled edge when a pair is unchanged. Color it alternately.
The first color selects one equation per trial and one per new
pair. Arrange to include $h_1$ by swapping the colors on its
component if necessary.

\fig{exchange}{5}{Alternate the choices around the cycle. Both
matchings have exactly one selected endpoint on each edge.}

One of $2^{11}=2048$ original coordinate selections thus works.
Keep the coordinates in trial order. The responses in order
of their proposed mates are a row permutation of the original
response matrix $M$. If the first three rows are $i,j,k$, the
products in \eqref{triangle} are
\[
          L=M_{i2}M_{j3}M_{k1},\qquad R=M_{i3}M_{j1}M_{k2}.
\]
The supplement encloses $BA^{-1}$ at each selection, checks
all entries nonzero and tries the $12\cdot11\cdot10$ ordered
triples of distinct rows. Every test gives
$10^7|L-R|>|L|+|R|$.
The $2\,703\,360$ comparisons therefore exclude \eqref{area}
for all $23!!=316\,234\,143\,225$ matchings. This proves
Theorem~\ref{pairs}.\hfill$\square$

\parthead{VIII\qquad EXCEPTIONAL MARKS}{Two ways to place the marks}
\section{When both orders work}\label{exception}

\begin{theorem}\label{double}
Fix the two neighboring starts and distinguish their triples.
Allow all regular, uniquely calibrated walls on the simultaneous
strict overlap, with roles within each triple forgotten.
Over the class of strictly positive frames the sharp maxima for
an earlier, later or unassigned scale are respectively six, four
and ten. They occur at the same frame and reading.
\end{theorem}

Signs identify the negative marks. Each order $b,c$ forces
$f=(b+K)/c$, hence also $e$. Swapping $b,c$ changes the required
value since $(b-c)(b+c+K)\ne0$. Thus both orders work precisely
when $fc=b+K$ and $eb=c+K$. The bounds on p.~3 apply to
each pencil. No strict plane belongs to both, since its normalized
intersections recover the roles by \ssec{strict}.

\begin{cor}[Unordered marks]\label{detector}
Suppose at least one assignment satisfies the mark relation.
A second exists exactly when
\[
            \Delta=bc(1+e)(1+f)-(b+c+K)^2=0 .
\]
\end{cor}
\begin{proof}
The test is symmetric in each positive pair. Choose a valid order
for the proof. With $S=b+c+K=c(1+f)>0$ we have
$\Delta=S(b(1+e)-S)=S(be-c-K)$.
\end{proof}
Without the compatibility assumption also require
$bc(2+e+f)=(b+c)S$. The two tests equate the product and sum
of $1+e,1+f$ with those of $S/b,S/c$. Strictness and the scale
level still need checking on each pencil.

\lead{One reading.}
In \eqref{sites} multiply rows $6,7$ by $s_6=70001/220000$ and
$s_7=7/13200$ respectively. Keep the other rows fixed. Take
\[
 k=11/50,\quad K=660/7,\quad b=132/25,\quad c=b+1/10000
\]
and $e=(c+K)/b$, $f=(b+K)/c$. At level $1/315$, each $n$ gives
a root in $(n,n+1)\cdot10^{-7}$ in the coordinate $r$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{\qquad}rr@{}}
\toprule
Order&\multicolumn{3}{c}{Earlier}&\multicolumn{2}{c}{Later}\\\midrule
As written&88066&159115&417418&164306&494268\\
Swap $e,f$ and $b,c$&88066&159180&417249&164309&494289\\
\bottomrule
\end{tabular}
\end{center}
The first intervals coincide across rows. Distinctness there
follows from the roles. Within each row all five intervals
are disjoint.

\newpage
\renewcommand{\running}{Certifying all ten planes}
\subsection{Direct checks on the real roots}\label{certify}

In each chart let $q=X_*/P_*$ and $h=Y_*/P_*$ be the local
fractions in \eqref{fractions}. Use $N,D,C$ from that same chart.
Clearing \eqref{law} at $1/315$ gives
\[
  315 X_* B_*-(P_*+X_*)\big((P_*+X_*)^2D(P_*N+X_*C)+B_*\big)=0,
  \qquad B_*=Y_* N^2 P_*^2 .
\]
The script \texttt{exception.py} evaluates each affine bracket at
zero and one. The polynomial changes sign at the two rational ends
of every indicated interval. After 180 rational bisections the
derivative excludes zero throughout each remaining box. Direct
interval evaluation there verifies both strict charts, the
intersection denominators, $0<A_i<1$ and exclusion of the
other scale from the target level.

On each of the twenty walls, the position brackets exclude zero.
Of the $6720$ tests on p.~\pageref{calibration} only the native
one can vanish, by real ball arithmetic at 960 bits. This
certifies unique calibration before erasure. Together with the
ordered bounds this proves Theorem~\ref{double}.\hfill$\square$

\subsection{A shared frame for the exceptional trials}

For each of the twelve full trials on p.~\pageref{trials} use the
same rescaled frame as on p.~\pageref{exception} and replace
$(k,e,f,b,c)$ by
\[
                 (k/s_6,e/s_6,f/s_7,b/s_7,c).
\]
The vectors $V,W,R$ stay fixed for every private parameter and
every variation of rows $3,4,5$. Hence both scale functions and
all their derivatives in \eqref{normal} stay fixed. The new marks
retain the required signs. The script checks the assignments and
all 24 calibrations again at the enclosed crossings.

Theorem~\ref{faces} now separates the same $4096$ frame classes.
As in \ssec{finish}, simple roots persist throughout a common
neighborhood of the center. With $a,b,s$ extra trials of the three
kinds this gives at least
\[
                  4096\cdot 6^a 4^b 10^s
\]
solutions for frames and planes. Each extra trial varies on its
own exceptional mark locus. Openness here is relative to those
equations. Theorem~\ref{many} remains the ambient open statement.

\subsection{Which labels survive?}
Throughout Theorem~\ref{double}, we know which triple came from
each start. We may lose the link between the scale and its start.
There is one more label we can erase. Keep the two triples intact
but forget which came first. In this experiment a surviving scale
can be tied to a start, tied to one of the two triples, or reported
on its own. These give different counts.

\newpage
\renewcommand{\running}{Three assignments on the same frame}
\section{When the triples can trade places}\label{exchange}

\begin{theorem}\label{threeorders}
In Theorem~\ref{double} also forget the assignment of whole triples to
the two fixed starts. For an earlier, later or unassigned scale the
sharp maxima are nine, six and fifteen. If the scale stays attached
to one triple but its start is unknown, the sharp maximum is eight.
\end{theorem}

\begin{proof}
Each direction admits at most two orders. If one admits two, name
the triples in that direction $u=(-k,e,f)$ and $v=(-K,b,c)$
with $b<c$. Then $eb=c+K$, $fc=b+K$ and
\[
        \frac ef=\frac{c(c+K)}{b(b+K)}>\frac cb>1.
\]
Two orders in reverse would similarly force $c/b>e/f$.
Thus there are at most three pencils. Given both forward orders, a third passes the mark test
precisely when $k$ belongs to
$\{be-f,bf-e,ce-f,cf-e\}$. Each pencil contributes at most
three earlier and two later planes. Attaching the scale to
$u$ permits at most $2\cdot3+2=8$, and to $v$ at most
$2\cdot2+3=7$. With at most one order each way the bound is five
for either attachment.

In \eqref{sites} multiply rows $1,6,7$ by $32,1/2,1/4$ respectively.
Take
\[
 u=(-6/55,1211/1100,1210/1101),\qquad
 v=(-11/100,11/10,1101/1000).
\]
Here $cf=e+k$ as well. Write $*$ for swapping the two positives.
At scale $1/900$ each entry $n$ brackets a root $r$ in
$(n,n+1)\cdot10^{-6}$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{\qquad}rr@{}}
\toprule
Order&\multicolumn{3}{c}{Earlier}&\multicolumn{2}{c}{Later}\\\midrule
$u,v$&216975&508793&3081247&366950&5049191\\
$u^*,v^*$&217630&506162&3067045&366794&5050179\\
$v,u$&217657&514371&3038292&366422&5053710\\
\bottomrule
\end{tabular}
\end{center}
With $900$ replacing $315$, \texttt{exception.py} repeats the
sign and strictness tests on p.~\pageref{certify}. All fifteen
roots are simple, the other scale misses the level, and all
$30\cdot6720$ calibration tests leave only the native assignments.
Distinct intervals separate the planes within each row.
The normalized intersections distinguish the rows.
\end{proof}

\parthead{IX\qquad THE THREE ASSIGNMENTS}{Local geometry}
\section{Where the fifteen planes meet in the data}\label{normalcross}

The fifteen planes stay distinct. What meets is the image of
three different assignments in the space of records.

\begin{theorem}\label{sheets}
At any record attaining fifteen in Theorem~\ref{threeorders},
the realizable records are locally three smooth hypersurfaces
with normal crossings. Nearby, if exactly $m$ sheets contain
the record, the counts for an earlier, later or unassigned scale
are exactly $3m,2m,5m$. These conclusions persist for nearby
positive frames. The triple intersection has codimension two
in the realizable image.
\end{theorem}

\begin{proof}
All three assignments are necessary. The triples must be distinct,
since identical ones give at most the two orders in one direction.
The two positive entries within each are distinct by regularity.
Hence the unordered data have local coordinates $(k,e,f,K,b,c,A)$,
even if some entries in different triples agree. Name the two
forward orders as in \ssec{exchange}. Their equations are
\[
                H_1=fc-b-K=0,\qquad H_2=eb-c-K=0 .
\]
The reverse equation $H_3=0$ has left side one of the four
expressions in braces on p.~\pageref{exchange} minus $k$.
On columns $(K,e,k)$ the derivative of $(H_1,H_2,H_3)$ has
determinant $b>0$, since $H_3$ is independent of $K$ and
$\partial_k H_3=-1$. The other five assignments stay excluded.

Each pencil must realize three earlier and two later roots,
with no shared plane. All roots are simple. Between the three
earlier roots Rolle's theorem already uses both allowed stationary
points of \eqref{level}. A multiple root would require another.
For the later pair use strict convexity in \eqref{convex}.
Both $q$ and $Q$ are nonconstant fractional linear coordinates
by Sections~\ref{interval} and~\ref{later}.

Each root now persists on its sheet by the implicit function
theorem. Strict signs, calibration exclusions and distinctness
persist as well. The ordered bounds on p.~3 exclude any other
roots, including remote ones. Thus the local image is exactly
$H_1H_2H_3=0$, of dimension six with a four-dimensional
triple intersection.
\end{proof}

\newpage
\renewcommand{\running}{A second set of full trials}
\section{Twelve crossings on the same frame}\label{joint}

Use the example on p.~\pageref{exchange}. Here $H_3=fc-e-k$.
The sheet coordinates have the explicit inverse
\[
 K=fc-b-H_1,\qquad e=(c+K+H_2)/b,\qquad k=fc-e-H_3
\]
with $b,c,f,A$ free. A scale attached to $u$ keeps three roots on
each forward sheet and two on the reverse sheet. A scale attached
to $v$ interchanges these weights.

\lead{Full trials.}
Use the sites \eqref{sites} with rows $1,6,7$ multiplied by
$32,1/2,1/4$. The old crossings need not work after changing
row 1. Here are twelve new ones. Divide the five integer columns
by $10\,000$ and use $K=fc-b$. The last two columns give
starting guesses for $-T_i^0,-T_i^1$.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{\quad}rr@{}}
\toprule
$i$&$k$&$e$&$f$&$b$&$c$&Seed 0&Seed 1\\\midrule
1&1076&10956&11367&10876&10573&5.0532501&0.3229083\\
2&1272&10873&11552&11181&10644&5.0653580&0.4165800\\
3&1262&11511&11224&11155&11762&4.7109145&0.5828471\\
4&1241&10667&11121&10832&11978&4.4991909&0.3692326\\
5&1380&11808&11332&10438&10751&4.7931397&0.4818159\\
6&1250&11496&11250&11076&10208&5.3434363&0.5394189\\
7&1380&11971&10731&10385&11281&4.7548990&0.6127410\\
8&988&11221&10650&10313&10229&5.2329792&0.3261864\\
9&1012&11132&11070&10877&9919&5.4813381&0.3706717\\
10&1214&10668&11596&11114&11456&4.6662734&0.3274754\\
11&1287&11781&10871&9992&11865&4.3373142&0.4163354\\
12&1335&10929&11302&10748&10472&5.0455050&0.3712350\\
\bottomrule

\end{tabular}
\end{center}

\lead{Verification.}
The program \texttt{joint.py} differentiates the 56 increasing
minors by cofactors and uses the shifted row $R-cW$ directly.
The tests of \ssec{checks} use 1024 bits, eight Newton steps
and radius $2^{-400}$. Each trial gives a transverse crossing,
positive coordinates on both charts, a unique assignment and
two uniquely calibrated walls. All $24\cdot6720$ interpolation
tests use cleared denominators.

Of the $4096$ determinants in \eqref{normal}, $2041$ are
negative and $2055$ positive. As a check, let $B_a$ have rows
$N_i^a$. Switching from zero to one on a subset $S$ gives
determinant $\det B_0$ times the principal minor of
$B_1 B_0^{-1}$ on $S$, by right multiplication by $B_0^{-1}$.
Both evaluations exclude zero and agree in sign in every case.

\newpage
\renewcommand{\running}{What the number counts}
\section{One more trial gives at least 61,440 solutions}\label{jointproduct}

\begin{theorem}\label{product15}
At a fixed positive true frame, twelve full neighboring trials
and one more trial with the triples and scale all unassigned
admit at least
\[
                        4096\cdot15=61\,440
\]
solutions for the frame class and the planes, all in strict
overlap. The first twelve true trials vary on an open set.
The extra record varies on an open subset of the triple
intersection of Theorem~\ref{sheets}.
\end{theorem}

\begin{proof}
The checked frame uses the coordinates of \ssec{frame}.
Rows $6,7,0,1,2$ still form a basis. Rows $3,4,5$ still start
with one. By Theorem~\ref{faces} and \ssec{residual}, outside
finitely many proper coincidence sets the $4096$ words give
different nearby frame classes. As in \ssec{finish}, the first
twelve true planes can then vary on an open set at the fixed
true frame. Keep one solution for each word.

Theorem~\ref{sheets} applies on a common neighborhood of the
frame and the extra record at $1/900$. Take all the frame
solutions inside it. The three equations depend only on the marks.
Thus the same extra record has all fifteen lifts on every selected
frame. It is realizable at the true frame as well.
\end{proof}

\lead{Other erasures.}
Keep both triples intact and unassigned. For any finite number
of independent extra records on this local triple intersection, the same argument gives at least
\[
                   4096\cdot9^a6^b15^s8^t7^w
\]
solutions. The exponents count scales tied to the earlier start,
later start, neither, $u$ and $v$, respectively. Each extra record
costs two conditions within its realizable image. We count exhibited
branches. The total number of possible frame classes is unrestricted
by this lower bound.

\begingroup\renewcommand{\baselinestretch}{1.0}\footnotesize
\par\smallskip\noindent\lab{A note on process}\enspace 
Learned Response Labs is a research collaboration between the author and AI systems. The author chose the problems and directed the research and review. OpenAI Codex generated much of the mathematics, prose and software. A separate Codex session and Anthropic Claude Code reviewed the counting arguments and examples. The calculations use SymPy and python-flint. ReportLab and pdfLaTeX produce the figures and paper. The author decides whether to circulate the work. This paper is a proof candidate pending external mathematical review.
\par\endgroup
\begingroup\renewcommand{\baselinestretch}{1.0}\footnotesize\setlength{\parskip}{0pt}

\smallskip\noindent{\footnotesize\color{teal}\sffamily
Copyright \textcopyright\ 2026 Adam Guetz.
Text and figures licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Software under Apache 2.0.}
\endgroup
\end{document}